\documentclass[11pt,a4paper]{article}
\usepackage[left=25mm,right=25mm,top=22mm,bottom=24mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{22,62,91}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Two-regular subhypergraphs of linear uniform hypergraphs},
  pdfauthor={Zhihan Wang},pdfsubject={Extremal combinatorics},
  pdfkeywords={linear hypergraphs, two-regular subhypergraphs, rainbow cycles, matchings, Lean}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\cR}{\mathcal R}
\newcommand{\cE}{\mathcal E}
\newcommand{\cP}{\mathcal P}
\newcommand{\cL}{\mathcal L}
\newcommand{\ttn}[1]{{\small\texttt{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\title{Two-regular subhypergraphs of linear\\uniform hypergraphs}
\author{Zhihan Wang}
\date{}

\begin{document}
\maketitle
\begin{abstract}
For each fixed $r\ge4$, we prove that an $n$-vertex linear $r$-uniform
hypergraph with no nonempty $2$-regular subhypergraph has
$O_r(n^{2-1/(r-2)}(\log n)^{2r+4})$ edges. This improves the power
$2-1/(r-1)$ in the previous upper bounds. Writing $q=r-2$, we find a
$2$-regular subhypergraph with at most
$O_r(n^{1-1/q+1/q^2}(\log n)^{2r+4})$ edges above the stated threshold.
In particular, for $r=4$ the two powers of $n$ are $3/2$ and $3/4$.
We project each edge onto its two vertices of smallest degree and use
the other vertices as colours. A random choice of the colour set,
with probabilities determined by two degree counts, gives a large
collection of short rainbow cycles on disjoint vertex sets. Two
subcollections use the same colours, each exactly once.
We also give a bound for several vertex-disjoint witnesses.
The finite bounds and the asymptotic improvement are formalized in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

A hypergraph $H$ on $V$ is a family of distinct subsets of $V$.
It is \emph{linear} if two distinct edges meet in at most one vertex,
and \emph{$r$-uniform} if each edge has $r$ vertices. Write
$d_H(v)$ for the number of edges containing $v$ and
$\supp H=\bigcup_{e\in H}e$. A \emph{$2$-regular subhypergraph} is
a nonempty subfamily $G\subseteq H$ with $d_G(v)=2$ for every
$v\in\supp G$. It need not span $V$. Let $f^{(r)}_2(n)$ be the
maximum number of edges of a linear $r$-uniform hypergraph on $n$
vertices with no such subfamily.

For graphs, the extremal examples are trees, so $f^{(2)}_2(n)=n-1$ for $n\ge1$.
For triples, Dellamonica et al.~\cite{DH} conjectured that
$f^{(3)}_2(n)=n^{1+o(1)}$, as proved by Janzer, Sudakov and
Tomon~\cite[Theorem~1.1]{JST}. In higher uniformity, the bounds
of~\cite[Theorem~1.3]{JST} specialized to degree two give
\begin{equation}\label{eq:previous}
 n^{2-2/(r-1)}\ll_r f^{(r)}_2(n)
 \ll_r n^{2-1/(r-1)}(\log n)^{O_r(1)}
 \qquad (r\ge4).
\end{equation}
The preprint~\cite[Corollary~11]{Wang} gives an upper bound of
$512r^3n^{2-1/(r-1)}$ even when only two vertex-disjoint
$2$-regular subhypergraphs are forbidden. Here we decrease the
exponent of $n$ in the upper bound for every fixed $r\ge4$.

Set $q=r-2$ and write
\[
  \alpha=2-\frac1q,\qquad \sigma=1-\frac1q+\frac1{q^2},
  \qquad \beta=2q+8.
\]
Let $\ell(n)=1+\log_2 n$ for $n\ge1$, with $\ell(0)=1$.

\begin{theorem}\label{th:main}
For each integer $q\ge2$ there is a constant $C_q>0$ such that, with
\[
  F_q(n)=C_q\,\ell(n)^\beta n^\alpha,\qquad
  W_q(n)=C_q\,\ell(n)^\beta n^\sigma,
\]
every linear $(q+2)$-uniform hypergraph $H$ on $n$ vertices with
$|H|>F_q(n)$ has a $2$-regular subhypergraph $G$ with
$|G|\le W_q(n)$.
\end{theorem}

We give an explicit choice of $C_q$ in~\eqref{eq:constant}.
Since $2|\supp G|=r|G|$, the bound on $|G|$ also gives a sublinear
bound on the number of vertices used. In particular, the conclusion
for $r=4$ holds above $C_2\ell(n)^{12}n^{3/2}$ edges with a witness
of at most $C_2\ell(n)^{12}n^{3/4}$ edges.

\begin{corollary}\label{cor:saving}
For each fixed $q\ge2$,
\[
  f^{(q+2)}_2(n)=O_q\bigl(n^{2-1/q}(\log n)^{2q+8}\bigr)
               =o\bigl(n^{2-1/(q+1)}\bigr).
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:main} to a maximizing family. The difference
of the powers in the two upper bounds is $1/(q(q+1))$, and every
fixed power of $\log n$ is $o(n^{1/(q(q+1))})$.
\end{proof}

\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$r$ & Lower power in~\eqref{eq:previous} & Earlier upper power
   & New upper power & Witness power\\
\midrule
$4$ & $4/3$ & $5/3$ & $3/2$ & $3/4$ \\
$5$ & $3/2$ & $7/4$ & $5/3$ & $7/9$ \\
$6$ & $8/5$ & $9/5$ & $7/4$ & $13/16$ \\
\bottomrule
\end{tabular}
\end{center}

We also obtain a packing result. The parameter $u$ lets us control
the size of the vertex set in which each witness is found.

\begin{theorem}\label{th:packing}
Let $q\ge2$, $r=q+2$ and let $t,u$ be positive integers with
$n\le tu$. If a linear $r$-uniform hypergraph $H$ on $n$ vertices has
\[
  |H|>4(16rt)^r F_q(u),
\]
then it contains $t$ pairwise vertex-disjoint $2$-regular
subhypergraphs. Each has at most $u$ vertices and at most $W_q(u)$ edges.
\end{theorem}

For $1\le t\le n$, put $u=\lceil n/t\rceil$. Then $u\le n$ and
$tu\le 2n$. Hence $t^\alpha F_q(u)\le 2^\alpha F_q(n)\le4F_q(n)$,
so it suffices to have $|H|>16(16r)^r t^{r-\alpha}F_q(n)$.
In particular the improved power holds for every fixed number of witnesses.

\subsection{Where the power comes from}\label{sec:idea}

An even cover is a nonempty subfamily in which all vertex degrees
are even. Linearity still allows positive degrees $4,6,\ldots$ in
such a cover. For the problem of finding
small even covers see, for example, the hypergraph Moore bound
of Bandeira et al.~\cite{Moore}. To force degree \emph{exactly} two
we separate the vertices into two classes. Each retained hyperedge
becomes an ordinary edge between two \emph{base vertices}, and its
other $q$ vertices form a list of colours. A cycle whose lists are
pairwise disjoint uses each of its base vertices twice and each of
its colours once. It remains to use every colour twice as well.

A useful observation of Lov\'asz, recorded in~\cite[Section~3]{DH},
is that the symmetric difference of two distinct matchings with
the same support is $2$-regular. Janzer, Sudakov and Tomon
use collections of rainbow cycles with the same set of colours
for triples~\cite[Section~3.1]{JST}. Their argument counts suitable
sequences and uses additional partitions to control overlaps between
sequences. We first construct a single collection of cycles, disjoint
on the base vertices, with bounded multiplicity at each colour.
We can then apply the matching observation to the colour sets of the
cycles. The cycles may have different lengths, and the colour sets
of two different cycles may coincide.

The other issue is how to obtain this collection in an irregular
hypergraph. Suppose for the moment that $|H|=nc$. Our choice of
the two lowest-degree endpoints gives a product inequality for
the other $q$ degrees. It allows a retained weight of order
$(c/n)^{q-1}$ per edge in expectation, up to logarithmic factors.
To find short cycles we need a total weight of order $n$ times a
polylogarithmic factor. Ignoring these factors, the balance is
\[
     nc\,(c/n)^{q-1}=n
     \quad\Longleftrightarrow\quad c^q=n^{q-1}.
\]
This gives the exponent $\alpha$. A lower cutoff on the degree
scale, of order $n^{1-1/q^2}$, bounds the number of colours we
need by order $n^\alpha/n^{1-1/q^2}=n^\sigma$, again up to
logarithmic factors.

Section~\ref{sec:cycle} gives the short-cycle estimate.
Section~\ref{sec:collision} turns repeated access to such cycles
into a witness. Sections~\ref{sec:sample} and~\ref{sec:scale}
construct a projection with this property. We choose the parameters
in Section~\ref{sec:close} and prove Theorem~\ref{th:packing} in
Section~\ref{sec:pack}. All graphs and probability spaces in the
proof are finite.

\section{Short rainbow cycles}\label{sec:cycle}

Fix a set $X\subseteq V$. A \emph{projection} is a linear family
$\cP$ on $V$ with $|e\setminus X|=2$ and $|e\cap X|=q$ for each
$e\in\cP$. Regard $e\setminus X$ as an edge of a graph on
$V\setminus X$ with colour list $\cL(e)=e\cap X$. This graph is
simple by linearity. For the same reason the edges whose lists
contain a given colour form a matching. We call a walk \emph{rainbow}
if the lists at its different steps are pairwise disjoint, counting
the steps with their multiplicities.

A \emph{circuit} of length at most $l$ means a nonempty subfamily
$P\subseteq\cP$ with $|P|\le l$, base degrees in $\{0,2\}$ and
colour degrees in $\{0,1\}$. A rainbow cycle is a circuit. Allowing
several components in the definition will be convenient.

We use the weighted closed-walk argument of Janzer and
Sudakov~\cite[Section~3]{JS}, including the reflection step for
repeated colours related to the Cauchy--Schwarz method
of Kim, Lee, Liu and Tran~\cite{KLLT}. For lists we apply reflection
to each colour separately. For context on rainbow Tur\'an problems
see~\cite{KMSV}. Lin~\cite[Theorem~1.1]{Lin} proves a rainbow cycle
theorem for weighted graphs with locally bounded lists. Here we
need an explicit length bound, since the total number of colours
on a cycle will occur in an exponent.

\begin{lemma}\label{lem:reflect}
For real symmetric matrices $Q,B$ of the same size, and nonnegative
integers $a,b,j$ with $a+b=2j$,
\[
   \tr(BQ^a BQ^b)\le\tr(B^2Q^{2j}).
\]
\end{lemma}
\begin{proof}
Write $F(a,b)=\tr(BQ^a BQ^b)$. By cyclicity of the trace, we can
choose a pair maximizing $F$ subject to $a+b=2j$ with $a\le j$.
For $U=Q^jB$ and $Z=Q^a B Q^{j-a}$, the sum of the squares of
the entries of $U-Z^\top$ gives
\[
  2F(a,b)=2\tr(UZ)
  \le \tr(UU^\top)+\tr(Z^\top Z)
  = F(0,2j)+F(2a,2j-2a).
\]
The last term is at most $F(a,b)$ by maximality.
\end{proof}

\begin{lemma}\label{lem:short}
Let $\cP$ be a projection with $q\ge1$ on a set $V$ of size $n$.
Suppose $d,k,D$ are positive integers satisfying
\begin{equation}\label{eq:walk}
   n<d^k,\qquad d(2k)^2q\le D.
\end{equation}
If $|\cP|>Dn$, then $\cP$ contains a circuit of length at most $2k$.
\end{lemma}
\begin{proof}
Repeatedly remove a base vertex of degree less than $D$ and its
incident edges. This removes at most $Dn$ edges in total,
so a nonempty graph remains. Restrict to its nonisolated vertices.
With $\delta_x$ the degree there, let $Q$ be the normalized
adjacency matrix, with $Q_{xy}=1/\sqrt{\delta_x\delta_y}$ on edges
and zero elsewhere. For $z\in X$ let $B_z$ agree with $Q$ on edges
whose lists contain $z$, and be zero elsewhere.
Each $B_z^2$ is diagonal by the matching property, and
\begin{equation}\label{eq:diag}
  \sum_{z\in X}(B_z^2)_{xx}
   =q\sum_{y\sim x}\frac1{\delta_x\delta_y}\le\frac qD .
\end{equation}
Write $T_i=\tr(Q^{2i})$. We have $T_0\le n$ and $T_i\ge1$,
since $Q$ fixes the nonzero vector $(\sqrt{\delta_x})_x$
and $T_i$ is the squared Frobenius norm of $Q^i$.

Give each walk weight equal to the product of the entries of $Q$
at its steps. Thus $T_i$ counts weighted closed walks of length $2i$,
summed over all starting vertices. For a fixed pair of distinct
positions and a fixed colour $z$, the total weight of such walks
having $z$ at both positions is
\[
  \tr(B_z Q^a B_z Q^b)\le\tr(B_z^2Q^{2i-2}),
  \qquad a+b=2i-2,
\]
by Lemma~\ref{lem:reflect}. Sum over colours, using~\eqref{eq:diag},
and over pairs of positions. Walks with a repeated colour have
total weight at most $(2i)^2(q/D)T_{i-1}$.

If there is no positive-length rainbow closed walk of length
at most $2k$, then $dT_i\le T_{i-1}$ for $1\le i\le k$.
Consequently $d^k\le d^kT_k\le T_0\le n$, contrary
to~\eqref{eq:walk}. Take a shortest nonempty closed segment of a
rainbow closed walk of length at most $2k$. It has no repeated
internal vertex. A two-step return would repeat the nonempty list
of its edge, and there are no loops. Hence the segment is a rainbow
cycle, whose hyperedges give the required circuit.
\end{proof}

\section{Two collections using the same colours}\label{sec:collision}

For a circuit $P$, write $B(P)=\supp P\setminus X$ for its base
vertices and $L(P)=\supp P\cap X$ for its palette. Both are nonempty.
If $|P|\le l$ and $q\ge2$, each has size at most $lq$.
We use matchings of palettes, indexed by the circuits. Thus two
circuits with the same palette still have distinct indices.

\begin{lemma}\label{lem:collision}
Let $\cP$ be a projection with $q\ge2$.
Let $l,s,t,K,b$ be positive integers with
\[
   lq\le s\le K,\qquad |X|\le tsK,\qquad (8K)^s<b .
\]
Put $u=t(s+1)s$. Suppose that for every set of at most $ub$ base
vertices and every set of at most $u$ colours there is a circuit
of length at most $l$ avoiding both sets.
Then $\cP$ contains a $2$-regular subhypergraph with at most $2tl$ edges.
\end{lemma}

\begin{proof}
Build a collection $\cR$ of $t(s+1)b$ circuits with disjoint base
sets such that each colour belongs to at most $b$ palettes.
At each step forbid all base vertices already used, and all colours
already used $b$ times. After $j$ steps at most $js$ base vertices
and $js/b$ colours are forbidden, by counting palette incidences.
These are within the two budgets as long as $j<t(s+1)b$.
A new circuit has a nonempty base set, so it is different from all
previous choices.

A matching of $i<t$ palettes excludes at most $isb$ circuits from
the next choice, including the $i$ circuits already used. Hence it
has at least
\[
   t(s+1)b-isb\ge (i+1)b
\]
extensions. Each matching of size $i+1$ is counted $i+1$ times.
Starting from the empty matching, we obtain at least $b^t$
matchings of size $t$.

Put $h=ts$. Each union of palettes in such a matching is a subset
of $X$ of size at most $h$. Pad it to size $h$ with an initial segment
of a fixed ordered set of $h$ new symbols. The number of possible
unions is at most
\[
  \binom{|X|+h}{h}\le
  \left(\frac{4(|X|+h)}{h}\right)^h
  \le (8K)^{st}< b^t .
\]
For the first inequality after the binomial coefficient one can use
$h^h\le(2h)!/h!=\binom{2h}{h}h!\le4^h h!$.

Take distinct matchings with equal union and discard the circuits
common to both. Every colour of a discarded circuit occurs nowhere
else in either matching. Every other colour still in use lies in one
circuit on each side and occurs on exactly one edge there. Every used
base vertex has degree two in its unique circuit. Distinct circuits
have no common edge since their base sets are disjoint. The union
of the remaining circuits is therefore nonempty, $2$-regular and
has at most $2tl$ edges.
\end{proof}

\begin{example}\label{ex:squares}
Take four disjoint squares $A,B,C,D$ on the base vertices, and
colours $x_i,y_i$ for $i\in\mathbb Z/8\mathbb Z$. In cyclic order
around each square attach the following lists to its four edges.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Square & Indices $i$ in order & List on edge $i$\\
\midrule
$A$ & $0,1,2,3$ & $\{x_i,y_i\}$\\
$B$ & $4,5,6,7$ & $\{x_i,y_i\}$\\
$C$ & $0,1,2,3$ & $\{x_i,y_{i+1}\}$\\
$D$ & $4,5,6,7$ & $\{x_i,y_{i+1}\}$\\
\bottomrule
\end{tabular}
\end{center}
Adding the two colours to each graph edge gives a linear $4$-uniform
hypergraph. Indeed, lists within a square are disjoint, and lists
from different squares have at most one common colour. The four
palettes are distinct, yet $\{A,B\}$ and $\{C,D\}$ are matchings with
the same union. All $16$ hyperedges together give a $2$-regular
subhypergraph. It is the only one. The base degrees force any
chosen square to be taken in full. The $x_i$ pair $A$ with $C$
and $B$ with $D$, and $y_4$ ties the two pairs together.
\end{example}

\section{Choosing a projection by weighted sampling}\label{sec:sample}

Let $S$ be a linear $r$-uniform family on $V$ with $M>0$ edges,
where $r=q+2$ and $q\ge2$. On each $e\in S$ designate two vertices
as endpoints and the other $q$ as colours. Write $g_e(v)=0$ for an
endpoint and $g_e(v)=1$ for a colour. A vertex can have different
roles in different edges. Independently mark each $v\in V$ with
probability $p_v$, and let $X$ be the set of marked vertices.
We retain an edge $e$ if the marks agree with $g_e$ everywhere on $e$.
The retained edges form a projection with colour set $X$.

Fix an integer $b\ge1$. Put
\[
  h_v(1)=p_v,\quad h_v(0)=1-p_v,\qquad
  a(1)=1,\quad a(0)=b,\qquad
  P_e=\prod_{v\in e}h_v(g_e(v)).
\]
Suppose $\rho,R>0$ satisfy
\begin{equation}\label{eq:local}
  P_e\ge\rho,\qquad
  a(g_e(v))d_S(v)\le4R\,h_v(g_e(v))
  \quad(e\in S,\ v\in e).
\end{equation}
Give a retained edge weight $w_e=\rho/P_e$, and every other edge
weight zero. Thus $0\le w_e\le1$ and $\E w_e=\rho$ for every edge,
even if the probabilities of retention are very different.
Write
\[
  W=\sum_{e\in S}w_e,\qquad \mu=M\rho,\qquad
  z_v=\sum_{e\ni v}w_e,\qquad
  \cE=\sum_{v\in X}z_v^2+b\sum_{v\notin X}z_v^2 .
\]
The coefficient $b$ compensates for the larger number of base
vertices that we must be able to forbid in Lemma~\ref{lem:collision}.

\begin{lemma}\label{lem:energy}
Under~\eqref{eq:local} one has
\begin{equation}\label{eq:averages}
  \E W=\mu,\qquad
  \E(|X|W)\le\mu\left(\sum_v p_v+r\right),\qquad
  \E\cE\le r\mu(b+4R\rho).
\end{equation}
\end{lemma}
\begin{proof}
For $v\notin e$ the mark at $v$ is independent of $w_e$. For
$v\in e$, use $\E(\ind{v\in X}w_e)\le\rho$. Summing proves the
second estimate, and the first follows from the choice of weights.

Write $a_v=1$ for $v\in X$ and $a_v=b$ otherwise. The diagonal
terms in $\E\cE$ contribute at most $br\mu$, since $w_e^2\le w_e$.
For distinct edges $e,f$ through $v$, their only common vertex is $v$.
If their roles there disagree, $w_e w_f=0$. If the roles agree,
the probability that both edges are retained is $P_eP_f/h_v(g_e(v))$.
Whenever $w_e>0$, we have $a_v=a(g_e(v))$. Consequently
\[
   \sum_{\substack{f\in S,\ f\ni v\\f\ne e}} \E(a_v w_e w_f)
   \le \frac{a(g_e(v))d_S(v)\rho^2}{h_v(g_e(v))}
   \le 4R\rho^2.
\]
Summing over the $rM$ incidences $(e,v)$ accounts for all ordered
off-diagonal terms.
\end{proof}

\begin{lemma}\label{lem:choose}
Assume~\eqref{eq:local}, and put $C=M/R$. If
\begin{equation}\label{eq:choose}
   C\ge1,\qquad A\ge100r,\qquad
   \sum_v p_v\le(r+1)C,\qquad bC\le\mu,
\end{equation}
then some marking satisfies
\begin{equation}\label{eq:good}
   W>\mu/2,\qquad |X|\le AC,\qquad C\cE\le2AW^2.
\end{equation}
\end{lemma}
\begin{proof}
Lemma~\ref{lem:energy} and $CR=M$ give
\[
  \E(|X|W)\le(2r+1)C\mu\le AC\mu/8,\qquad
  C\E\cE\le r\mu(bC+4M\rho)\le5r\mu^2\le A\mu^2/8.
\]
The expected value of the left side below is at most $3\mu/4$,
so we may choose a marking for which
\[
  \frac{\mu}{2}+\frac{|X|W}{AC}+\frac{C\cE}{A\mu}<W .
\]
Each term is nonnegative. Bounding the terms in turn gives
$W>\mu/2$, $|X|<AC$, and $C\cE<A\mu W<2AW^2$.
\end{proof}

\begin{lemma}\label{lem:avoid}
Let $u$ be a positive integer and $n=|V|$. Suppose~\eqref{eq:walk} holds. For a marking with
$W>2Dn$ and $16u\cE\le W^2$, a circuit of length at most $2k$
can be found among the retained edges after forbidding any set
of at most $ub$ base vertices and any set of at most $u$ colours.
\end{lemma}
\begin{proof}
Let $Y\subseteq V\setminus X$ and $Z\subseteq X$ be the forbidden
sets. By Cauchy--Schwarz,
\[
 \left(\sum_{v\in Y}z_v\right)^2
    \le ub\sum_{v\notin X}z_v^2\le u\cE,\qquad
 \left(\sum_{v\in Z}z_v\right)^2
    \le u\sum_{v\in X}z_v^2\le u\cE .
\]
Each set costs at most $W/4$ in incident weight. The remaining
weight is at least $W/2>Dn$. Each edge has weight at most one,
so Lemma~\ref{lem:short} applies to the remaining projection.
\end{proof}

\section{The degree scale}\label{sec:scale}

We now specify the roles and the probabilities. It is useful to let
$N$ be an upper bound on $n$ and to work with a family $H$ of
exactly $m=Nc$ edges. Write $\delta(v)=d_H(v)$. By linearity,
$\delta(v)\le n$ for each $v$, since different edges through $v$
have disjoint sets of other vertices.

\begin{lemma}\label{lem:orient}
Let $q\ge2$ and let $H$ be a linear $(q+2)$-uniform family of
$Nc$ edges on $n\le N$ vertices. Suppose $N,c,b,J,L$ are positive
integers with
\begin{equation}\label{eq:floor}
  bc\le J\le N,\qquad J^q\le N^{q-1}c,\qquad bN<2^L .
\end{equation}
There exist a subfamily $S$ of $M\ge Nc/L$ edges, a common scale
$J\le R\le2bN$, and a choice of two endpoints for each $e\in S$
such that, writing $Y_e$ for the other $q$ vertices,
\begin{align}
   \delta(v)&\le R\quad(v\in e),&
   b\delta(v)&\le R\quad(v\in e\setminus Y_e),\label{eq:deg}\\
   R^q c^{q-1}&\le 2^q N^{q-1}\prod_{v\in Y_e}(c+\delta(v)).
   \label{eq:prod}
\end{align}
\end{lemma}
\begin{proof}
In each edge $e$ take the two vertices of smallest degree as
endpoints, breaking ties arbitrarily. Let $E_e$ be the larger of
their two degrees and let $\Delta_e$ be the largest degree in $e$.
The other $q$ vertices all have degree at least $E_e$, and at
least one has degree $\Delta_e$. Define
\[
   R_e=\max\{J,\Delta_e,bE_e\},\qquad
   \Pi_e=\prod_{v\in Y_e}(c+\delta(v)).
\]
We claim that $R_e^q c^{q-1}\le N^{q-1}\Pi_e$. Indeed,
$\Pi_e$ is at least each of $c^q$, $\Delta_e c^{q-1}$ and
$E_e^q$. The three terms in the maximum are handled respectively by
\[
 J^q c^{q-1}\le N^{q-1} c^q,\qquad
 \Delta_e^q\le N^{q-1}\Delta_e,\qquad
 b^q c^{q-1}\le N^{q-1}.
\]
The last inequality follows from $(bc)^q\le J^q\le N^{q-1}c$.
This is where choosing the two smallest degrees lets us control
even edges whose endpoints both have high degree.

Round $R_e$ up to $2^{1+\fl{\log_2 R_e}}$, which is at most $2R_e$.
Since $1\le R_e\le bN<2^L$, there are at most $L$ rounded values.
Use the most frequent value $R$ and take $S$ to consist of all edges
assigned this value. The claim and the rounding give~\eqref{eq:prod},
and~\eqref{eq:deg} follows from the definition of $R_e$.
\end{proof}

\begin{lemma}\label{lem:rates}
In the setting of Lemma~\ref{lem:orient}, designate $Y_e$ as
the colours in $e$, put $C=M/R$, and take
\begin{equation}\label{eq:rates}
 p_v=\min\left\{\frac12,\frac{c+\delta(v)+L d_S(v)}{4RL}\right\},
 \qquad
 \rho=\frac{1}{4(8L)^q}\left(\frac cN\right)^{q-1}.
\end{equation}
Then~\eqref{eq:local} holds and $\sum_v p_v\le (r+1)C$.
\end{lemma}
\begin{proof}
For $v$ on an edge of $S$, we have $c\le R$ and
$d_S(v)\le\delta(v)\le R$. Truncation at $1/2$ therefore preserves
both inequalities
\[
     p_v\ge\frac{c+\delta(v)}{4RL},
     \qquad p_v\ge\frac{d_S(v)}{4R}.
\]
The first, together with~\eqref{eq:prod}, gives
\[
 P_e\ge\frac14\prod_{v\in Y_e}\frac{c+\delta(v)}{4RL}
     \ge\frac{c^{q-1}}{4(8L)^q N^{q-1}}=\rho .
\]
The second gives the local degree inequality for a colour.
For an endpoint, $b d_S(v)\le R\le4R(1-p_v)$ by~\eqref{eq:deg}.
Finally $nc\le m\le LM$, so summing~\eqref{eq:rates} gives
\[
    \sum_v p_v\le\frac{nc+rm+LrM}{4RL}
       \le\frac{1+2r}{4}\,C\le(r+1)C.\qedhere
\]
\end{proof}

The two degree terms in~\eqref{eq:rates} have different purposes.
The original degrees preserve the product estimate after passage
to $S$. The degrees in $S$ control the pair terms in
Lemma~\ref{lem:energy} with a cost proportional to $R$, even though
only a $1/L$ fraction of the edges may remain.

\subsection{A finite criterion}

The next proposition separates the combinatorial argument from
the choice of powers of $n$ and $\log n$. The first line
of~\eqref{eq:resources} ensures that enough vertices may be forbidden.
The second ensures that the number of matchings exceeds the number
of possible unions of palettes.

\begin{proposition}\label{prop:criterion}
Let $q\ge2$, $r=q+2$, and let $H$ be a linear $r$-uniform family
on $n\le N$ vertices with at least $Nc$ edges. All parameters in
the hypotheses below are positive integers. Suppose~\eqref{eq:floor}
holds and
\begin{equation}\label{eq:density}
 N<d^k,\qquad D\ge d(2k)^2q,\qquad
 16L(8L)^qD N^{q-1}\le c^q.
\end{equation}
Let $A\ge100r$, $s\ge2kq$ and suppose
\begin{equation}\label{eq:resources}
\begin{aligned}
  U&\ge32(s+1)sA,  & 2bLU&\le c, & 4k&\le U,\\
  K&\ge s,         & 2AU&\le sK, & (8K)^s&<b .
\end{aligned}
\end{equation}
If $Nc\le Jw$, then $H$ contains a $2$-regular subhypergraph with
at most $w$ edges.
\end{proposition}

\begin{proof}
Take exactly $Nc$ edges and apply Lemmas~\ref{lem:orient}
and~\ref{lem:rates} to this family. Since $M\ge Nc/L$,
\begin{equation}\label{eq:mass}
 \mu=M\rho\ge\frac{Nc^q}{4L(8L)^q N^{q-1}}\ge4DN .
\end{equation}
The bounds on $R$ give
\[
   U\le\frac c{2bL}\le C=\frac MR\le\frac{Nc}J\le w,
   \qquad bC\le\frac{bNc}J\le N\le\mu .
\]
We may therefore choose a marking as in Lemma~\ref{lem:choose}.

Take $t=\fl{C/U}\ge1$, so that $tU\le C\le2tU$.
Put $u=t(s+1)s$. By~\eqref{eq:resources} and~\eqref{eq:good},
\[
    |X|\le AC\le2AtU\le tsK,\qquad
    32uA\le tU\le C,\qquad 16u\cE\le W^2.
\]
Also $W>\mu/2\ge2Dn$. Lemma~\ref{lem:avoid} now gives the
avoidance property required in Lemma~\ref{lem:collision} for
$l=2k$. The resulting witness has at most $4tk\le tU\le w$ edges.
\end{proof}

\section{Choosing the parameters}\label{sec:close}

Fix $q\ge2$ and set $r=q+2$. For this section define
\begin{equation}\label{eq:parameters}
  A=100r,\quad M_q=1024(2q+1)A^2,\quad
  e=2q+5,\quad \beta=e+3,\quad \lambda=2(e+\beta).
\end{equation}
Write $g(N)=1+\fl{\log_2 N}$ for $N\ge1$ and $T=M_q g(N)$.
The size of $M_q$ serves only to simplify the estimates.

\begin{proposition}\label{prop:scale}
For a positive integer $a$ set $N=a^{q^2}$ and
\[
   k=1+\fl{\log_{T^e}(a^q)},\qquad
   B=T^\beta,\qquad c=B(a^q)^{q-1}.
\]
If $k\ge\lambda$, every linear $(q+2)$-uniform hypergraph on
at most $N$ vertices with at least $Nc$ edges contains a
$2$-regular subhypergraph with at most $ac$ edges.
\end{proposition}

\begin{proof}
Use Proposition~\ref{prop:criterion} with the parameters
\begin{equation}\label{eq:table}
\begin{aligned}
  L&=2g(N), & J&=N/a, & w&=ac,\\
  d&=(T^e)^q, & D&=d(2k)^2q, & s&=2kq,\\
  U&=32(s+1)sA, & K&=64(s+1)A^2, & b&=T^s .
\end{aligned}
\end{equation}
Thus $Jw=Nc$, and
\begin{equation}\label{eq:k}
   T^{e(k-1)}\le a^q<T^{ek},\qquad N<d^k,\qquad k\le g(N).
\end{equation}
For the last inequality use $T^e\ge2$ and $a^q\le N$.

\emph{Fitting the colour multiplicity.}
To construct the collection in Lemma~\ref{lem:collision},
we first verify the key estimate
\begin{equation}\label{eq:gap}
    bB=T^{s+\beta}\le a^{q-1}.
\end{equation}
Indeed $e(q-1)-2q^2=3q-5\ge q/2$. As $k\ge2(e+\beta)$,
\[
    \bigl(e(q-1)-2q^2\bigr)k
       \ge q(e+\beta)\ge e(q-1)+q\beta .
\]
Equivalently $(s+\beta)q\le e(k-1)(q-1)$, which
with~\eqref{eq:k} proves~\eqref{eq:gap}.
Now $J=a^{q-1}(a^q)^{q-1}$, so $bc\le J\le N$. Moreover
\[
 J^q=N^{q-1}(a^q)^{q-1}\le N^{q-1}c,\qquad
 bN\le N^2<2^L .
\]
This verifies~\eqref{eq:floor}.

\emph{Enough retained weight.}
Since $16Lq$, $8L$ and $2k$ are each at most $T$,
\[
  16L(8L)^q(2k)^2 q\le T^{q+3}\le T^{3q}.
\]
Multiplying by $d$ gives at most $B^q$. Since
$c^q=B^q N^{q-1}$, we obtain~\eqref{eq:density}.

\emph{The two forbidden-set budgets.}
We have $2AU=sK$, $K\ge s$ and $U\ge4k$. By~\eqref{eq:k},
\[
  8K=512(s+1)A^2\le512(2q+1)g(N)A^2<T,
\]
so $(8K)^s<b$. Finally, $2U\le sK$, whence
$2LU\le T^3\le B$. Since $b\le a^{q-1}\le(a^q)^{q-1}$
by~\eqref{eq:gap}, this gives $2bLU\le c$.
All the conditions in~\eqref{eq:resources} follow.
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{th:main}]
With the constants in~\eqref{eq:parameters}, put $h=eq\lambda$
and choose
\begin{equation}\label{eq:constant}
   I_q=2(2hM_q)^{2h},\qquad
   C_q=I_q+\bigl(M_q(q^2+1)\bigr)^\beta\,2^{2q^2}.
\end{equation}
There are no edges for $n=0$. For $n\ge1$ take
\[
   a=2^{1+\fl{(\log_2 n)/q^2}},\qquad N=a^{q^2}.
\]
Then $n\le N\le2^{q^2}n$ and $g(N)\le(q^2+1)g(n)$.
Use the notation of Proposition~\ref{prop:scale}. Since
$\alpha,\sigma\le2$ and $g(n)\le\ell(n)$,
\[
   Nc=B N^\alpha\le F_q(n),\qquad
   ac=B N^\sigma\le W_q(n).
\]
Thus the proposition gives the assertion if $k\ge\lambda$.

If $k<\lambda$, then $N<T^h$ by~\eqref{eq:k}. For positive
integers $x,j$ the inequalities
$x\le j(1+\fl{x/j})\le j2^{\fl{x/j}}$ give
$x^j\le j^j2^x$. Hence
\[
  N^2<T^{2h}\le(2hM_q)^{2h}2^{g(N)}
     \le I_q N .
\]
In particular $n\le I_q$. By linearity, each vertex pair belongs
to at most one edge, so $|H|\le n^2\le I_q n^\alpha\le F_q(n)$.
The hypothesis of the theorem is then impossible.
\end{proof}

\section{Vertex-disjoint witnesses}\label{sec:pack}

A witness may use vertices of high degree in the ambient family.
Deleting all edges meeting it could consume too many edges for
iteration. We choose a small vertex set containing a witness
and bound the cost of deleting the entire set at the same time.

\begin{lemma}\label{lem:block}
Suppose $t,u$ are positive integers with $n\le tu$ and $16r\le u$.
Let $S$ be a linear $r$-uniform family on $n$ vertices, where
$r\ge4$, with $M=|S|>0$ and $16rtn\le M$. There is a set $X$
with $|X|\le u$ such that
\[
  |\{e\in S:e\subseteq X\}|>\frac{M}{2(16rt)^r},
  \qquad
  |\{e\in S:e\cap X\ne\varnothing\}|\le\frac M{2t}.
\]
\end{lemma}
\begin{proof}
Include vertices in $X$ independently with probability $p=1/(16rt)$.
Let $Y$ be the number of edges contained in $X$, so $\E Y=Mp^r=\nu$.
Assign vertex $v$ a cost $w_v=M+2tu\,d_S(v)$ and put
$w(X)=\sum_{v\in X}w_v$. For a given $e\in S$, conditioning on
$e\subseteq X$ leaves the other marks independent. Since $d_S(v)\le n$,
\begin{align*}
 \E\bigl(w(X)\mid e\subseteq X\bigr)
   &\le p(nM+2tu\,rM)+r(M+2tu\,n)\\
   &\le \left(\frac1{16}+\frac18+\frac1{16}+\frac18\right)Mu
    <\frac{Mu}{2}.
\end{align*}
The four terms use $n\le tu$, the value of $p$, $u\ge16r$ and
$M\ge16rtn$, respectively. Thus $\E(Yw(X))<\nu Mu/2$.
Some choice of $X$ satisfies
\[
    Mu\nu+2Yw(X)<2MuY .
\]
It has $Y>\nu/2$ and $w(X)<Mu$. The latter bounds both $|X|$
and $\sum_{v\in X}d_S(v)$, which counts every edge meeting $X$
at least once.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:packing}]
Write $m=|H|$. Keep the same vertex set and, after each step, remove
all edges meeting the chosen set $X$. We maintain at least
$(1-i/(2t))m$ edges after $i$ steps. Before each of the $t$ steps
the current family $S$ therefore has
\[
  M=|S|\ge m/2>2(16rt)^r F_q(u)>(16rt)^2 u ,
\]
using $F_q(u)\ge u$. Since $n\le tu$ and $M\le n^2\le t^2u^2$,
we have $M\ge16rtn$ and $u\ge16r$. Apply Lemma~\ref{lem:block}.
There are more than $F_q(u)$ edges in $X$, and $|X|\le u$.
Both $F_q$ and $W_q$ are nondecreasing, so Theorem~\ref{th:main}
applied on the vertex set $X$ supplies the required witness
with at most $W_q(u)$ edges. At most $M/(2t)\le m/(2t)$ edges are
removed, preserving the asserted lower bound. All later witnesses
avoid $X$ and hence the support of the current witness.
\end{proof}

\section{Formal verification and scope}\label{sec:formal}

The companion file \ttn{anc/LinearRegular.lean} uses Lean~4.33.1
and Mathlib~\cite{Lean,Mathlib}. All names below are relative to
the namespace \ttn{LinearRegular}. An edge is a finite set of vertices,
and a family is a finite set of edges. The definitions
\ttn{Linear}, \ttn{Uniform}, \ttn{supp} and \ttn{TwoRegular} encode
the conventions of Section~\ref{sec:intro}. The extremal function
is a maximum over families on \ttn{Fin n}. The empty family is
admissible, and \ttn{attained} shows that the maximum is attained.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Principal declarations\\
\midrule
Lemmas~\ref{lem:reflect} and~\ref{lem:short}
    & \texttt{Walk.adjacent}, \texttt{Walk.short\_return}, \texttt{short\_circuit}\\
Lemma~\ref{lem:collision}
    & \texttt{Pack.twins}, \texttt{build}, \texttt{collision}, \texttt{force}\\
Lemmas~\ref{lem:energy}--\ref{lem:avoid}
    & \texttt{Trial.Scheme.second}, \texttt{Trial.select}, \texttt{Weight.supply}\\
Lemmas~\ref{lem:orient} and~\ref{lem:rates}
    & \texttt{Slice.product\_scale}, \texttt{Slice.bucket}, \texttt{Slice.make\_scheme}\\
Propositions~\ref{prop:criterion} and~\ref{prop:scale}
    & \texttt{criterion}, \texttt{at\_scale}\\
Theorem~\ref{th:main}
    & \texttt{forcing}, \texttt{direct}, \texttt{four\_uniform}\\
Size of the support & \texttt{support\_identity}, \texttt{witness\_sublinear}\\
Corollary~\ref{cor:saving}
    & \texttt{extremal\_bound}, \texttt{asymptotic\_bound}, \texttt{power\_saving}\\
Lemma~\ref{lem:block} and Theorem~\ref{th:packing}
    & \texttt{Packing.one\_block}, \texttt{Packing.disjoint\_witnesses}\\
Choice $u=\lceil n/t\rceil$ & \texttt{Packing.packing\_bound}\\
\bottomrule
\end{tabular}
\end{center}

In the formal proof a circuit is specified by its degree conditions,
with no connectivity requirement. Closed walks with marked steps
are counted by matrix recurrences. The probability space consists
of all Boolean functions on the vertex type, with a product weight.
The proof first works with integer powers and then converts the
bounds to real powers. The example, numerical checks and
comparisons with earlier literature are separate from the Lean
statements.

The companion pins the toolchain and the library versions.
In \ttn{anc}, after fetching the dependencies with
\ttn{lake exe cache get}, run \ttn{lake env python -B verify.py}.
The script compiles a fresh copy, checks the reported axiom
dependencies of all $198$ named theorems and runs
\ttn{leanchecker} on the new declarations relative to the imported
environment. The only reported axioms are \ttn{propext},
\ttn{Classical.choice} and \ttn{Quot.sound}. The optional flag
\ttn{-{}-fresh} also requests replay from an empty environment,
including the imports.
The script runs exact finite checks, including an enumeration
of all $2^{16}$ subfamilies in Example~\ref{ex:squares}.

\paragraph{Checking the statement.}
The type of \ttn{direct} contains no project-specific definitions.
It quantifies over $r\ge4$, a positive constant depending only on
$r$, and all families of subsets of $\{0,\ldots,n-1\}$.
It spells out the pairwise intersection bound and the edge
sizes. The conclusion includes a nonempty subfamily in which every
vertex has degree zero or two, the exact support identity and the
bound on the number of edges. The two occurrences of the logarithmic
power use $2r+4=2q+8$.

\paragraph{Remaining gap.}
For $r=4$, the lower power $4/3$ in~\eqref{eq:previous}
and the upper power $3/2$ leave open the order of $f^{(4)}_2(n)$.
In general the difference between the new upper power and the
lower power is $(q-1)/(q(q+1))$. In the proof above the factor
$(c/N)^{q-1}$ in~\eqref{eq:rates} already determines the power of
$n$ in~\eqref{eq:mass}. Reducing the logarithmic losses in the
cycle estimate alone would leave this power unchanged.

\paragraph{AI disclosure.}
Under the contributor's direction, OpenAI Codex (GPT-6) was used
for the literature search, mathematical development, Lean
formalization, software and writing. The work is predominantly
AI-generated. No human verification of the arguments is claimed.
The mechanical checks do not establish priority or certify the
interpretation of the formal statements.

\end{document}